\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=27mm,top=25mm,bottom=24mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath,microtype}
\usepackage{xcolor,fancyhdr,booktabs,tikz,caption}
\definecolor{ink}{HTML}{163D50}
\definecolor{teal}{HTML}{15665E}
\usepackage[colorlinks,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdftitle={The almost-Schur inequality on fixed three- and four-manifolds},
 pdfauthor={Xiangzhi Cao}]{hyperref}
\newtheoremstyle{result}{7pt}{7pt}{\itshape}{}{\color{ink}\bfseries}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newcommand{\head}[1]{\par\medskip\noindent\textbf{\color{ink}#1.}\enspace}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\Rm}{\operatorname{Rm}}
\newcommand{\vol}{\operatorname{Vol}}
\newcommand{\dv}{\,dV}
\newcommand{\oscR}{\mathcal V}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\cS}{\mathcal S}
\newcommand{\cW}{\mathcal W}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\avg}{\overline R}

\newcommand{\de}{\delta_L}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\cC}{\mathcal C}

\newcommand{\eps}{\varepsilon}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\small\color{teal}\textsc{Research draft}\quad$\cdot$\quad 21 December 2026}\\[10pt]
{\LARGE\bfseries\color{ink}The almost-Schur inequality on fixed\\[2pt]
three- and four-manifolds}\\[8pt]
{\large Xiangzhi Cao\textsuperscript{1}}
\end{center}
\footnotetext[1]{Nanjing Xiaozhuang University, Nanjing 211171, China. Email: \texttt{aaa7756kijlp@163.com}.}

\begin{abstract}
Can a constant depending only on the topology control the variance of scalar curvature by the squared $L^2$ norm of traceless Ricci curvature? We give a negative answer on every closed connected three-manifold and on the standard four-sphere. Our examples have unit volume and uniformly bounded curvature. The traceless Ricci tensor tends uniformly to zero, yet the variance stays bounded away from zero. We obtain these metrics by joining a hyperbolic region to a flat cylinder through a torus cusp. For unit-volume metrics with traceless Ricci tensor of $L^p$ norm at most $t>0$, the supremum of the variance is infinite in dimension three. On the standard four-sphere it is $384\pi^2+12t^2$ for $p\ge2$ and infinite for $p<2$. These suprema persist if the total scalar curvature is prescribed to be zero or required to be positive.
\end{abstract}

\section[Main results]{The question and the main results}\label{sec:intro}
Let $(M^n,g)$ be a smooth closed connected Riemannian manifold of dimension $n\ge3$. Denote its scalar curvature by $R_g$ and its traceless Ricci tensor by $E_g$. Write
\[
 E_g=\Ric_g-\frac{R_g}{n}g,\qquad
 \avg_g=\frac{1}{\vol_g M}\int_M R_g\dv_g,\qquad
 \oscR(g)=\int_M(R_g-\avg_g)^2\dv_g .
\]
When $\vol_g M=1$, $\oscR(g)$ is the variance of $R_g$. All norms use the metric in the expression under consideration.

Schur's lemma says that $E_g=0$ forces $R_g$ to be constant. De Lellis and Topping \cite[Theorem~0.1]{DT} proved the sharp quantitative estimate
\begin{equation}\label{eq:adt}
 \oscR(g)\le \frac{4n(n-1)}{(n-2)^2}\int_M |E_g|^2\dv_g
 \qquad\text{if }\Ric_g\ge0 .
\end{equation}
Ge and Wang \cite{GW4,GW3} showed that $R_g\ge0$ suffices in dimensions three and four. What remains if all curvature sign assumptions are removed?

De Lellis and Topping \cite[p.~2 and \S3 of the preprint]{DT} gave counterexamples on spheres in dimensions at least five. Their three-dimensional examples vary the topology. They asked whether a constant $C(M)$ could replace the coefficient in \eqref{eq:adt} on a \emph{fixed} three- or four-manifold. See also \cite[p.~1 of the preprint]{GW3}.

\begin{thm}[Failure on fixed manifolds]\label{thm:fixed}
Let $M$ be any closed connected smooth three-manifold or the standard smooth $S^4$. There exist smooth unit-volume metrics $g_j$ on $M$ such that
\[
 \sup_j\|\Rm_{g_j}\|_\infty<\infty,\qquad
 \|E_{g_j}\|_\infty\longrightarrow0,\qquad
 \liminf_{j\to\infty}\oscR(g_j)>0 .
\]
\end{thm}
To see the consequence for \eqref{eq:adt}, observe that $\int_M |E_{g_j}|^2\dv_{g_j}\le\|E_{g_j}\|_\infty^2$ by unit volume. The right side of any proposed estimate with a finite $C(M)$ tends to zero, whereas its left side stays bounded away from zero.

The example has two regions of positive volume. Each is Einstein, but their Einstein constants differ. A long collar allows the local scalar curvature to change by a fixed amount while the traceless Ricci tensor stays uniformly small. 

\newpage
\subsection*{How large can the variance be?}
For $t>0$ and $1\le p\le\infty$ let
\[
 \cS_p(M,t)=
 \sup\bigl\{\oscR(g)\ \big|\ \vol_g M=1,\ \|E_g\|_{L^p(g)}\le t\bigr\}.
\]
Here the supremum ranges over all smooth metrics satisfying the two displayed conditions. In particular, we impose no upper bound on the full curvature tensor in this problem.

\begin{thm}[Sharp suprema]\label{thm:sharp}
For every $t>0$ and every closed connected smooth three-manifold $M^3$,
\[
 \cS_p(M^3,t)=+\infty\qquad(1\le p\le\infty).
\]
On the standard four-sphere,
\begin{equation}\label{eq:sharp}
 \cS_p(S^4,t)=
 \begin{cases}
 +\infty, &1\le p<2,\\
 384\pi^2+12t^2, &2\le p\le\infty .
 \end{cases}
\end{equation}
Each supremum is unchanged if the class of metrics is restricted to $\avg_g=0$, or if it is restricted to $\avg_g>0$. The finite supremum in \eqref{eq:sharp} is never attained. In dimension three, one can arrange $\|E_g\|_\infty\to0$ and $\oscR(g)\to\infty$ along the same sequence under either restriction.
\end{thm}

On $S^4$, the unrestricted problem at $t=0$ has value zero by Schur's lemma. Thus for $p\ge2$ the supremum jumps from $0$ at $t=0$ to a right-hand limit of $384\pi^2$.

\subsection*{Why two regions suffice}
The main idea can be seen before constructing any transition metric. Set $A=n(n-1)$. A hyperbolic region of sectional curvature $-1$ and a flat region both satisfy $E=0$. Their scalar curvatures are $-A$ and $0$, respectively. If their volumes are $v$ and $B$, then for every constant $c$,
\begin{align}
 \int_M(R-c)^2\dv
 &\ge v(A+c)^2+Bc^2 \notag\\
 &=(v+B)\left(c+\frac{Av}{v+B}\right)^2+\frac{A^2vB}{v+B}.
 \label{eq:two}
\end{align}
The choice $c=\avg$ gives a positive lower bound independent of the geometry between the two regions. The task is to join them with $|E|$ small \emph{everywhere} and to recover the original smooth manifold.

Sections~\ref{sec:top} and \ref{sec:fill} construct the joining region. We then use the same construction twice. The parameter $L$ tends to infinity.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Flat volume before scaling & Purpose & After scaling to unit volume\\
\midrule
$B=1$ & Theorem~\ref{thm:fixed}, \S\ref{sec:normal} & The full curvature stays bounded.\\
$B=L$ & Theorem~\ref{thm:sharp}, \S\S\ref{sec:profile}--\ref{sec:four} & The cylinder occupies almost all the volume.\\
\bottomrule
\end{tabular}
\end{center}
The second choice leaves room for a conformal perturbation on the cylinder. Section~\ref{sec:yam} explains why positive total scalar curvature is compatible with a negative Yamabe constant in these examples.

\newpage
\section[Topology and cusps]{Why the manifold stays fixed}\label{sec:top}
We describe the topological input separately from the metric construction. In both dimensions we remove disjoint tubular neighborhoods, put a hyperbolic metric on the interior of the resulting compact manifold, and reattach the \emph{same} neighborhoods using the original boundary identifications.

\subsection{The two hyperbolic exteriors}
\head{Dimension three}
Choose a circle bounding a disk inside a coordinate ball in $M^3$. Myers \cite[Theorem~1.1]{Myers} shows that this circle is homotopic to a knot $K$ with excellent exterior. The boundary conditions in his theorem are vacuous because $M$ is closed. The exterior is the complement of the interior of a tubular neighborhood of $K$.

The knot is null-homotopic. In particular the restriction $TM|_K$ is orientable, even if $M$ is not. Since $TM|_K=TK\oplus\nu K$ and $TK$ is trivial, the normal plane bundle $\nu K$ is orientable. Every oriented real plane bundle over a circle is trivial. Hence the neighborhood to be filled back in is $D^2\times S^1$, with boundary a two-torus.

The property of an excellent exterior that we use is hyperbolization. With this torus boundary its interior admits a complete finite-volume hyperbolic metric with one cusp. For the nonorientable case see Myers \cite[p.~116]{Myers} and Kegel et al.\ \cite[p.~4, footnote~2]{Kegel}.

\head{Dimension four}
Use the link of five tori in the standard smooth four-sphere due to Ivan\v{s}i\'c \cite{Ivan1,Ivan2}. Martelli \cite[Theorem~1(2) and \S1.2.2]{Martelli} describes its finite-volume hyperbolic complement with five torus cusps. The specified filling attaches five copies of $D^2\times\T^2$ and gives a manifold diffeomorphic to the standard $S^4$. We use this explicit smooth identification.

\subsection{Boundary coordinates and the filling maps}
Write $N$ for either hyperbolic interior, $V=\vol(N)$, and $m=n-1$. In each cusp the metric, beyond a fixed cross-section, takes the form
\begin{equation}\label{eq:cusp}
 [0,\infty)\times\T^m,\qquad dr^2+e^{-2r}h .
\end{equation}
Here $h$ has a constant positive definite matrix in lattice coordinates. This follows by writing the upper half-space metric as $y^{-2}(dy^2+|dx|^2)$, setting $y=y_0e^r$, and taking the translation quotient of each horosphere.

Let $N_L$ denote the compact region obtained by cutting each cusp at $r=L$. Moving the cut only adds a product collar. Transport the filling maps along these collars. On each end fix the whole gluing map
\[
 \Phi\colon\partial D^2\times\T^{n-2}\longrightarrow\partial_i N_L .
\]
The image of $\partial D^2\times\{x\}$ is the meridian. It must bound a disk in the attached piece.

Every diffeomorphism of $\T^2$ or $\T^3$ is isotopic to an affine map in lattice coordinates. See \cite[Corollary~20]{SS} for $\T^3$. Extending the isotopy across a collar leaves the diffeomorphism type unchanged. We pull $h$ back by this affine representative and retain the letter $h$. Its matrix in $(\theta,x)$ is constant but may have mixed entries. Here $\theta$ has period $2\pi$ and parametrizes the meridian. We will change the matrix while keeping these coordinates fixed.

\newpage
\section[The metric construction]{A smooth filling with small traceless Ricci curvature}\label{sec:fill}
We now work on the fixed filling from Section~\ref{sec:top}. The curvature bounds below are pointwise. The transition collars have small volume, but this alone would give no control of $\|E\|_\infty$.

\begin{lem}\label{lem:fill}
Let $n\in\{3,4\}$, $m=n-1$ and $A=n(n-1)$. For all sufficiently large $L$ and every $B>0$, there is a smooth metric $G=G_{L,B}$ which agrees with the hyperbolic metric on $N_L$ and contains a flat product cylinder of volume $B$. It satisfies
\begin{align}
 \|\Rm_G\|_\infty&\le C,\qquad \|E_G\|_\infty\le\frac{C}{L}, \label{eq:point}\\
 \vol_G M&=V+B+o(1),\quad
 \int_M R_G\dv_G=-AV+o(1),\quad
 \int_M R_G^2\dv_G=A^2V+o(1). \label{eq:mom}
\end{align}
The cylinder's cross-section has exponentially small diameter. In dimension four, $\int_M|W_G|^2\dv_G=o(1)$ for the Weyl tensor $W_G$. All errors tend to zero as $L\to\infty$ uniformly in $B$.
\end{lem}

\begin{proof}
Choose a smooth nondecreasing $\chi\colon[0,1]\to[0,1]$ equal to $0$ near $0$ and $1$ near $1$. Each new piece has its own distance coordinate $s$ starting at zero. We describe the construction at one cusp. All constants may be chosen uniformly over the finitely many cusps.

\head{Step 1. Slow down the contraction}
Continue \eqref{eq:cusp} for a distance $L$ with the metric
\[
 ds^2+e^{2u(s)}h,\qquad
 u(0)=-L,\qquad u'(s)=-1+\chi\left(\frac{s}{L}\right).
\]
At the initial end $u(s)=-L-s$, so the metric agrees with the original cusp at $r=L+s$. At the other end $u$ is constant. The final scale is
\begin{equation}\label{eq:delta}
 \de=e^{u(L)}=e^{-c_0 L},\qquad
 c_0=2-\int_0^1\chi(z)\,dz\in(1,2).
\end{equation}
For a warping function $f=e^u$ and flat fiber, planes containing $\partial_s$ and planes tangent to the fiber have sectional curvatures
\[
 K_{\rm rad}=-\frac{f''}{f}=-(u')^2-u'',\qquad
 K_{\rm tan}=-\left(\frac{f'}{f}\right)^2=-(u')^2.
\]
These are the curvature operator eigenvalues. Summing the sectional curvatures through a unit vector gives the two Ricci eigenvalues, of multiplicities $1$ and $m$,
\[
 \lambda_r=mK_{\rm rad}=-m(u')^2-mu'',\qquad
 \lambda_t=K_{\rm rad}+(m-1)K_{\rm tan}=-m(u')^2-u''.
\]
Set $d=\lambda_r-\lambda_t=-(m-1)u''$. Subtracting the average eigenvalue leaves $\frac{m}{m+1}d$ once and $-\frac{1}{m+1}d$ with multiplicity $m$. Consequently
\begin{equation}\label{eq:warped}
 |E|=(n-2)\sqrt{\frac{n-1}{n}}\,|u''|,\qquad
 R=-n(n-1)(u')^2-2(n-1)u'' .
\end{equation}
The term $(u')^2$ cancels from $E$ and remains in $R$. Thus $R$ changes from $-A$ to $0$ while $|E|\le C/L$, since $u''(s)=L^{-1}\chi'(s/L)$. The full curvature stays bounded and $u\le-L$ bounds the collar volume by $CL e^{-mL}$.

\newpage
\head{Step 2. Make the meridian orthogonal to the other circles}
Fix a flat constant-coefficient metric $h_0$ on $\T^{n-2}$ and write $H_*=d\theta^2+h_0$. On a collar of length $L$ take
\[
 ds^2+\de^2 H(s/L),\qquad H(z)=(1-\chi(z))h+\chi(z)H_* .
\]
The path lies in a compact subset of the positive definite matrices and is constant near each endpoint. To see why the small factor $\de$ causes no curvature blow-up, lift to the universal cover and use coordinates $z=s/L$ and $y=\frac{\de}{L}(\theta,x)$. The metric becomes
\[
 L^2\left(dz^2+\sum_{i,j} H_{ij}(z)\,dy^i dy^j\right).
\]
The expression in parentheses has bounded curvature independently of $L$. The change of coordinates is needed only locally. Thus $|\Rm|=O(L^{-2})$ also on the quotient. The original volume element gives volume $O(L\de^m)$.

\head{Step 3. Insert a flat cylinder of prescribed volume}
On one chosen end use a product with section $\de^2 H_*$ and length
\begin{equation}\label{eq:length}
 \ell_{L,B}=\frac{B}{\de^m\,\vol_{H_*}(\T^m)} .
\end{equation}
Its volume is exactly $B$, and both $R$ and $E$ vanish there. This is the only piece that depends on $B$. Skip this step at every other end.

\head{Step 4. Open the meridian and fill it by a disk}
Closing a circle of radius $\de$ with a disk scaled down by $\de$ could create large curvature. We first enlarge just this circle, keeping the remaining $n-2$ directions small. On $[0,L^2]$ use
\[
 ds^2+a(s)^2d\theta^2+\de^2 h_0,\qquad
 \log a(s)=\log\de+\log\left(\frac{L}{\de}\right)\chi\left(\frac{s}{L^2}\right).
\]
Put $w=\log a$. Because $\log(L/\de)=O(L)$, we get $|w'|\le C/L$ and $|w''|\le C/L^3$. The surface factor has Gaussian curvature $-\frac{a''}{a}=-w''-(w')^2=O(L^{-2})$. Every other curvature operator eigenvalue is zero. In fact $a\le L$, so the volume is bounded by
\[
 2\pi\,\vol_{h_0}(\T^{n-2})\,\de^{n-2}\int_0^{L^2} a(s)\,ds
 \le C L^3\de^{n-2}.
\]

On the unit disk choose a fixed smooth metric $q=d\rho^2+f_0(\rho)^2d\theta^2$ with $f_0(\rho)=\rho$ near the center, $f_0>0$ for $\rho>0$, and $f_0=1$ near $\rho=1$. Attach the cap with metric
\[
 L^2q+\de^2h_0\qquad\text{on }D^2\times\T^{n-2}.
\]
At the center the metric is Euclidean in the disk directions after scaling. The inward distance $L(1-\rho)$ identifies the product collar with the end of the previous piece. Only the disk contributes curvature. The cap has $|\Rm|=O(L^{-2})$ and volume $O(L^2\de^{n-2})$.

\head{Collecting the estimates}
All joins agree on open collars. The omitted cusp tails have volume $O(e^{-mL})$, by integration of $e^{-mr}$. Equation~\eqref{eq:delta} and $n-2>0$ imply that all added pieces except the flat cylinder have total volume $o(1)$. Their curvature is uniformly bounded. On $N_L$ one has $R=-A$ and $E=0$. This proves \eqref{eq:point} and \eqref{eq:mom}. In dimension four $W$ vanishes on $N_L$ and on the flat cylinder, so its squared integral tends to zero as well.
\end{proof}

\newpage
\section[Normalization]{Volume normalization and the fixed-manifold example}\label{sec:normal}
\subsection{Scaling identities}
Let $U=\vol_G M$ and $g=U^{-2/n}G$. Under a constant rescaling $g=c^2G$ the Levi-Civita connection is unchanged. So is the Ricci tensor viewed as a covariant two-tensor. Since $R_g=c^{-2}R_G$, the product $R_g g=R_G G$ is also unchanged. Thus $E_g=E_G$ as tensors, whereas $|E_g|_g=c^{-2}|E_G|_G$. With $c=U^{-1/n}$ this yields
\begin{align}
 \vol_g M&=1,\qquad
 \|E_g\|_p=U^{2/n-1/p}\|E_G\|_p,\qquad
 \|\Rm_g\|_\infty=U^{2/n}\|\Rm_G\|_\infty,\label{eq:scale}\\
 \avg_g&=U^{2/n-1}\int_M R_G\dv_G,\qquad
 \int_M R_g^2\dv_g=U^{4/n-1}\int_M R_G^2\dv_G.\label{eq:scaleR}
\end{align}
Here $1/p$ is read as zero when $p=\infty$. Subtracting the square of the mean in the unit-volume metric gives
\begin{equation}\label{eq:scalevar}
 \oscR(g)=U^{4/n-1}\left\{\int_M R_G^2\dv_G
        -\frac1U\left(\int_M R_G\dv_G\right)^2\right\}.
\end{equation}

\subsection{A cylinder of volume one}
\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
Use $G=G_{L,1}$ and send $L$ to infinity. By Lemma~\ref{lem:fill}, $U\to V+1$. Equations~\eqref{eq:point} and \eqref{eq:scale} therefore give bounded full curvature and $\|E_g\|_\infty\to0$.

Already \eqref{eq:two}, with $v=\vol_G N_L$ and $B=1$, gives a positive lower bound before normalization. In fact, \eqref{eq:mom} and \eqref{eq:scalevar} give the exact limit
\[
 \lim_{L\to\infty}\oscR(g)
 =(V+1)^{4/n-1}\left(A^2V-\frac{A^2V^2}{V+1}\right)
 =(V+1)^{4/n-1}\frac{A^2 V}{V+1}>0 .
\]
Taking any sequence $L_j\to\infty$ proves the assertion.
\end{proof}

\subsection{Where the geometry degenerates}
The normalized cylinder has length $D=U^{-1/n}\ell_{L,1}\to\infty$ by \eqref{eq:length}. Its cross-section shrinks. The function $\phi(s)=\sin(2\pi s/D)$ on the cylinder, extended by zero, is in $H^1(M)$ because it vanishes at both ends. The cross-sectional area is constant, so $\phi$ has mean zero and
\[
 \lambda_1(g)\le
 \frac{\int_M|\nabla\phi|^2\dv_g}{\int_M\phi^2\dv_g}
 =\frac{4\pi^2}{D^2}\longrightarrow0 .
\]
Here $\lambda_1$ is the first positive eigenvalue of $-\Delta_g$. This explains the role of the spectral term in Cheng's estimate \cite{Cheng}. For $\Ric_g\ge-(n-1)K g$, $K\ge0$, that estimate multiplies the coefficient in \eqref{eq:adt} by $1+\frac{nK}{\lambda_1}$. Our metrics admit a common positive $K$, but $\lambda_1$ has no uniform positive lower bound.

\newpage
\section[The sharp bound]{The four-dimensional upper bound and the remaining task}\label{sec:profile}
We turn to Theorem~\ref{thm:sharp}. Before choosing a new cylinder volume, we identify exactly what an almost maximizing sequence must accomplish in dimension four.

\subsection{The upper bound and nonattainment}
Let $\cW(g)=\int_M |W_g|^2\dv_g$, where $|W_g|$ is the Hilbert--Schmidt norm of the Weyl tensor as an endomorphism of $\Lambda^2$. In an orthonormal frame the convention is $|W|^2=\sum_{i<j,\,k<l}W_{ijkl}^2$, one quarter of the squared norm with all four indices unrestricted. The Chern--Gauss--Bonnet formula in dimension four is
\begin{equation}\label{eq:cgb}
 8\pi^2\chi(M)=\cW(g)-\frac12\int_M|E_g|^2\dv_g
                         +\frac1{24}\int_M R_g^2\dv_g .
\end{equation}
Since $\chi(S^4)=2$, for every unit-volume metric on $S^4$ we obtain
\begin{equation}\label{eq:gb}
 \oscR(g)=384\pi^2+12\|E_g\|_2^2-24\cW(g)-\avg_g^2 .
\end{equation}
The constant $384\pi^2$ comes from $24\cdot 8\pi^2\chi(S^4)$. If $p\ge2$ and $\|E_g\|_p\le t$, H\"older's inequality on a space of volume one gives $\|E_g\|_2\le t$. Dropping the two nonpositive terms proves the upper bound in \eqref{eq:sharp}.

Equality would force $W_g=0$ and $\avg_g=0$. The first condition implies local conformal flatness. By Kuiper's theorem \cite{Kuiper}, a compact simply connected locally conformally flat sphere is conformally diffeomorphic to the round sphere. Hence after a diffeomorphism $g=v^2g_{\rm rd}$ with $v>0$, where $g_{\rm rd}$ has sectional curvature one. Its total scalar curvature satisfies
\[
 \int_{S^4}R_g\dv_g=
 \int_{S^4}\bigl(6|\nabla v|^2+12v^2\bigr)\dv_{g_{\rm rd}}>0 .
\]
This contradicts the second condition. The upper bound cannot be attained.

\subsection{Three terms to control}
Rearranging \eqref{eq:gb} for any admissible metric and $p\ge2$ gives the following sum of three errors.
\begin{equation}\label{eq:gap}
 384\pi^2+12t^2-\oscR(g)
  =12\bigl(t^2-\|E_g\|_2^2\bigr)+24\cW(g)+\avg_g^2 .
\end{equation}
All three terms are nonnegative. The filling already makes $\cW$ small. In four dimensions $\cW$ is invariant under conformal changes, so we can address the other two terms by modifying the flat cylinder.

Why use an oscillating conformal factor? For a function $u$ supported in the flat cylinder, the change in total scalar curvature of $e^{2u}g$ is an integral involving $|u'|^2$. On the same cylinder the leading term of the traceless Ricci tensor involves $u''$. Consider $u=L^{-2}F(Ls)$ away from the ends. Its derivatives are
\[
 u'=L^{-1}F'(Ls),\qquad u''=F''(Ls).
\]
The first tends uniformly to zero for a fixed periodic $F$, while the second retains its amplitude. This is how we can vary the Ricci norm without a large change in the mean.

For $p\ge2$ the goal is to have $|E|$ close to $t$ on almost all of the volume. For $p<2$ we will concentrate $|E|$ on short subintervals to make its $L^2$ norm arbitrarily large while its $L^p$ norm stays below $t$.

\newpage
\section[The cylinder perturbation]{Two conformal perturbations on the same cylinder}\label{sec:pert}
\subsection{A cylinder occupying almost all the volume}
Take $G=G_{L,L}$ in Lemma~\ref{lem:fill}. Set $U_L=\vol_G M=L+V+o(1)$ and $g_L=U_L^{-2/n}G$. Combining \eqref{eq:point}--\eqref{eq:mom} with \eqref{eq:scale}--\eqref{eq:scaleR} gives
\begin{align}
 \|E_{g_L}\|_\infty &= O(L^{2/n-1}),\qquad
 \avg_{g_L}=(-AV+o(1))L^{2/n-1},\label{eq:background}\\
 \int_M R_{g_L}^2\dv_{g_L}&=(A^2V+o(1))L^{4/n-1} .\label{eq:backgroundR}
\end{align}
In particular, the mean approaches zero through negative values. The powers of $L$ have different effects in dimensions three and four.
\begin{center}
\small
\begin{tabular}{@{}cccc@{}}
\toprule
$n$ & $\|E_{g_L}\|_\infty$ & $\avg_{g_L}$ & $\displaystyle\int_M R_{g_L}^2\dv_{g_L}$\\[2pt]
\midrule
$3$ & $O(L^{-1/3})$ & $(-6V+o(1))L^{-1/3}$ & $(36V+o(1))L^{1/3}$\\
$4$ & $O(L^{-1/2})$ & $(-12V+o(1))L^{-1/2}$ & $144V+o(1)$\\
\bottomrule
\end{tabular}
\end{center}
In dimension four the last entry can be read directly from \eqref{eq:gb}. Indeed, $\cW(g_L)\to0$ by Lemma~\ref{lem:fill} and conformal invariance, and $\|E_{g_L}\|_2\le\|E_{g_L}\|_\infty\to0$. Since the mean tends to zero, we get
\[
 144V=\lim_{L\to\infty}\int_{S^4} R_{g_L}^2\dv_{g_L}=384\pi^2 .
\]
Thus the unperturbed metrics already give the constant term in \eqref{eq:sharp}. The perturbation below supplies the extra $12t^2$ in the limit for $p\ge2$.

The hyperbolic region now has sectional curvature $-U_L^{2/n}$. This explains why the bounded-curvature conclusion of Theorem~\ref{thm:fixed} is specific to the first sequence.

Let $\cC_L$ be the flat cylinder in $g_L$, with length $D_L=U_L^{-1/n}\ell_{L,L}$ and constant cross-sectional area $\sigma_L$. Then $D_L$ grows exponentially by \eqref{eq:delta} and \eqref{eq:length}. For any integrable function of the axial distance $s$,
\begin{equation}\label{eq:area}
 \sigma_L D_L=\frac{L}{U_L}\longrightarrow1,\qquad
 \int_{\cC_L} f(s)\dv_{g_L}=\frac{L}{U_L}\,\frac{1}{D_L}
                                  \int_0^{D_L} f(s)\,ds .
\end{equation}
In particular, strips of length one at the two ends have total volume $O(D_L^{-1})$.

\subsection{Prescribing a periodic profile}
\begin{lem}\label{lem:profile}
In dimension four, let $b$ be a smooth real $1$-periodic function with $\int_0^1 b(s)\,ds=0$. There exist unit-volume metrics $\widehat g_L$ conformal to $g_L$ such that
\[
 \|E_{\widehat g_L}\|_{L^p(\widehat g_L)}\longrightarrow\|b\|_{L^p(0,1)}
 \quad(1\le p\le\infty),\qquad
 \cW(\widehat g_L)\longrightarrow0 .
\]
In dimension three there exist unit-volume metrics $\widehat g_L$ conformal to $g_L$ with $\|E_{\widehat g_L}\|_\infty\to0$ and $\oscR(\widehat g_L)\to\infty$.

In either dimension one may choose $\avg_{\widehat g_L}=0$ for all large $L$, or $\avg_{\widehat g_L}>0$ with $\avg_{\widehat g_L}\to0$.
\end{lem}

\newpage
\begin{proof}[Proof of Lemma~\ref{lem:profile}]
We modify the metric only on $\cC_L$. One term in the conformal factor will set the sign of the total scalar curvature. The other will determine the limiting norm of $E$.

\head{Choosing the two terms}
Let $0\le\eta_L\le1$ be a smooth cutoff which vanishes near the endpoints of $[0,D_L]$ and equals one on $[1,D_L-1]$. Use translates of a fixed cutoff so that its first two derivatives are bounded independently of $L$.

In dimension four choose a smooth $1$-periodic $F$ with $F''=b/\sqrt3$. To obtain it, first integrate $b/\sqrt3$ over $[0,s]$. This primitive is periodic since $b$ has zero mean. Subtract the mean of the primitive and integrate once more to get a periodic $F$. In dimension three take $F=0$. For $0\le a\le1$ set
\begin{equation}\label{eq:perturb}
 u(s)=\eta_L(s)\left(a L^{-1/8}\sin s+L^{-2} F(Ls)\right),\qquad
 \widetilde g=e^{2u}g_L .
\end{equation}
Extend $u$ by zero. Inside $[1,D_L-1]$ the derivatives are
\[
 u'=a L^{-1/8}\cos s+L^{-1}F'(Ls),\qquad
 u''=-a L^{-1/8}\sin s+F''(Ls).
\]
Thus the term involving $F$ has vanishing first derivative in the limit while its second derivative reproduces the desired profile. Throughout the proof, $F$ is fixed and all error estimates are uniform in $a$. On the entire cylinder $\|u\|_\infty+\|u'\|_\infty=O_F(L^{-1/8})$, so $\vol_{\widetilde g}M=1+o(1)$.

\head{Controlling the sign of the mean}
With $\Delta=\operatorname{div}\nabla$, the conformal change formula is
\[
 R_{\widetilde g}\dv_{\widetilde g}
 = e^{(n-2)u}\bigl(R_{g_L}-2(n-1)\Delta u
       -(n-1)(n-2)|\nabla u|^2\bigr)\dv_{g_L}.
\]
The scalar term integrates to $\avg_{g_L}$ because $g_L$ has volume one and $R_{g_L}=0$ on the support of $u$. Integration by parts gives
\[
 \int_M e^{(n-2)u}\Delta u\dv_{g_L}
 =-(n-2)\int_M e^{(n-2)u}|\nabla u|^2\dv_{g_L}.
\]
Combining the two gradient terms yields the exact identity
\begin{equation}\label{eq:sign}
 \int_M R_{\widetilde g}\dv_{\widetilde g}
 =\avg_{g_L}+(n-1)(n-2)J_L(a),\qquad
 J_L(a)=\int_{\cC_L}e^{(n-2)u}|u'|^2\dv_{g_L}.
\end{equation}
For $a=0$, $u'=O_F(L^{-1})$ even on the end strips. Hence $J_L(0)=O_F(L^{-2})$, too small to change the negative sign in \eqref{eq:background}.

For $a=1$ the end strips contribute $O_F(L^{-1/4}D_L^{-1})$. On the interior we have
\[
 e^{(n-2)u}|u'|^2=L^{-1/4}\cos^2 s+o_F(L^{-1/4})
\]
uniformly in $s$. Since the mean of $\cos^2s$ on a growing interval tends to $\tfrac12$, \eqref{eq:area} gives $J_L(1)=(\tfrac12+o(1))L^{-1/4}$. We chose the exponent $\tfrac18$ in \eqref{eq:perturb} so that the square decays more slowly than both $L^{-1/3}$ and $L^{-1/2}$. It follows that \eqref{eq:sign} is positive at $a=1$ for large $L$. Continuity gives an $a_L\in(0,1)$ for which it vanishes. In both cases the integral tends to zero.

\newpage
\head{Controlling the traceless Ricci tensor}
To compute this norm, begin with the Ricci transformation law
\[
 \Ric_{\widetilde g}=\Ric_{g_L}-(n-2)(\nabla^2u-du\otimes du)
 -\bigl(\Delta u+(n-2)|\nabla u|^2\bigr)g_L .
\]
For any covariant two-tensor $T$, $(\tr_{\widetilde g}T)\widetilde g=(\tr_{g_L}T)g_L$. Thus the trace-free part is the same in either metric, and the last term drops out. On the cylinder $\Ric_{g_L}=0$ and $ds$ is parallel, so
\[
 E_{\widetilde g}=-(n-2)(\nabla^2u-du\otimes du)^\circ
 =-(n-2)\bigl(u''-(u')^2\bigr)(ds\otimes ds)^\circ .
\]
In a $g_L$-orthonormal frame with first covector $ds$, the diagonal entries of $(ds\otimes ds)^\circ$ are $1-\tfrac1n$ and $-\tfrac1n$ repeated $n-1$ times. Its squared norm is $\frac{n-1}{n}$. Changing the norm to $\widetilde g$ gives
\begin{equation}\label{eq:trace}
 |E_{\widetilde g}|_{\widetilde g}
 =(n-2)\sqrt{\frac{n-1}{n}}\,e^{-2u}|u''-(u')^2| .
\end{equation}
The coefficient is $\sqrt3$ for $n=4$, which explains the normalization of $F''$. On the end strips the extra derivatives of the high-frequency term are controlled by
\[
 \bigl(L^{-2}\eta_L F(Ls)\bigr)''
 =\eta_L F''(Ls)+2L^{-1}\eta_L'F'(Ls)+L^{-2}\eta_L''F(Ls).
\]
The second derivative of the other term is $O(L^{-1/8})$ everywhere. By \eqref{eq:trace}, in dimension four
\[
 \bigl|\,|E_{\widetilde g}|_{\widetilde g}-\eta_L(s)|b(Ls)|\,\bigr|
 \le C_F L^{-1/8}.
\]
For $p<\infty$, each period has axial length $1/L$. Splitting the interior into complete periods and a remainder of length less than $1/L$ gives
\[
 \frac1{D_L}\int_1^{D_L-1}|b(Ls)|^p\,ds
 =\frac{D_L-2}{D_L}\int_0^1|b(z)|^p\,dz+O_{b,p}\left(\frac1{LD_L}\right).
\]
The volume element changes by a factor $e^{nu}=1+o(1)$ uniformly. The integrand is bounded on the two end strips and their volume tends to zero. Thus \eqref{eq:area} and the preceding estimates give
\[
 \int_{\cC_L}|E_{\widetilde g}|_{\widetilde g}^p\dv_{\widetilde g}
 \longrightarrow \int_0^1 |b(z)|^p\,dz .
\]
For $p=\infty$, the inequality $\eta_L\le1$ gives the upper bound. The interior contains a full period on which $\eta_L=1$, giving the matching lower bound. Outside the cylinder \eqref{eq:background} applies.

\head{Final normalization}
Put $\widehat g_L=(\vol_{\widetilde g}M)^{-2/n}\widetilde g$. By \eqref{eq:scale} this changes each norm by a factor $1+o(1)$ and preserves the sign of the mean. In four dimensions $\cW$ is conformally invariant. 

In three dimensions $F=0$, so \eqref{eq:trace} gives $\|E_{\widehat g_L}\|_\infty\to0$. On $N_L$ the perturbation vanishes. The scalar curvature there is $-6U_L^{2/3}$ before the final normalization and the volume is $\vol_G(N_L)/U_L$. Thus
\[
 \int_{N_L} R_{\widehat g_L}^2\dv_{\widehat g_L}
 =(1+o(1))\,36U_L^{4/3}\frac{\vol_G(N_L)}{U_L}
 =(36V+o(1))L^{1/3}\longrightarrow\infty.
\]
The square of the mean tends to zero. This proves the lemma.
\end{proof}

\newpage
\section[Sharpness]{Approaching the upper bound and concentrating curvature}\label{sec:four}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:sharp}]
In dimension three, Lemma~\ref{lem:profile} gives $\|E_{\widehat g_L}\|_\infty\to0$ while $\oscR(\widehat g_L)\to\infty$. Unit volume implies $\|E_{\widehat g_L}\|_p\le\|E_{\widehat g_L}\|_\infty$. Thus for every fixed $t>0$ the metrics are admissible for all sufficiently large $L$.

On $S^4$, combine \eqref{eq:gb} with Lemma~\ref{lem:profile}. For every \emph{fixed} smooth mean-zero periodic function $b$ we have
\[
 \|E_{\widehat g_L}\|_p\longrightarrow\|b\|_{L^p(0,1)},\qquad
 \oscR(\widehat g_L)\longrightarrow384\pi^2+12\|b\|_{L^2(0,1)}^2 .
\]
Whenever $\|b\|_p<t$, the strict margin ensures admissibility for large $L$. Hence, for either choice of the mean, we have the lower bound
\begin{equation}\label{eq:profilelower}
 \cS_p(S^4,t)\ge384\pi^2+12\|b\|_2^2
 \qquad\text{for every such }b\text{ with }\|b\|_p<t.
\end{equation}
It remains to choose one-dimensional profiles. Figure~\ref{fig:profiles} illustrates the two choices.

\begin{center}
\begin{tikzpicture}[x=5.7cm,y=0.71cm,font=\footnotesize]
 \foreach \k in {0,1.29}{
  \begin{scope}[shift={(\k,0)}]
   \draw[gray!42,thin,densely dashed] (0,1)--(1,1) (0,-1)--(1,-1);
   \draw[black!70,thin] (0,-1.1)--(0,1.1) (0,0)--(1.03,0);
   \foreach \x/\t in {0/0,0.5/{\frac12},1/1}{
    \draw[black!60] (\x,-1.07)--(\x,-1.0);
    \node[below] at (\x,-1.06) {$\t$};
   }
   \node[left] at (0,1) {$1$};
   \node[left] at (0,-1) {$-1$};
   \node[right] at (1.01,0) {$s$};
  \end{scope}}
 \node[above] at (.5,1.15) {Nearly constant magnitude};
 \node[above] at (1.79,1.15) {Concentration on two intervals};
 \draw[teal,very thick] plot[domain=0:1,samples=151]
  (\x,{(exp(5*sin(360*\x))-exp(-5*sin(360*\x)))/(exp(5*sin(360*\x))+exp(-5*sin(360*\x)))});
 \begin{scope}[shift={(1.29,0)}]
 \draw[ink,very thick] (0,0)--(.052,0)
 plot[domain=-.958:.958,samples=91] ({.10+.05*\x},{exp(1-1/(1-\x*\x))})
 --(.148,0)--(.552,0)
 plot[domain=-.958:.958,samples=91] ({.60+.05*\x},{-exp(1-1/(1-\x*\x))})
 --(.648,0)--(1,0);
 \end{scope}
\end{tikzpicture}
\captionof{figure}{Mean-zero profiles over one period. The left panel shows $b_5$ divided by $t(1-\tfrac15)$. The right panel shows a pair of smooth bumps with opposite signs, rescaled to have peak magnitude one.}\label{fig:profiles}
\end{center}

\head{Case $2\le p\le\infty$}
We want $|b|$ to be nearly constant while $b$ has mean zero. For integers $j\ge2$, let
\[
 b_j(s)=t\left(1-\frac1j\right)\tanh\bigl(j\sin(2\pi s)\bigr).
\]
A half-period translation changes its sign, so the mean vanishes. Moreover, $\|b_j\|_p\le\|b_j\|_\infty<t$. At every point where $\sin(2\pi s)\ne0$, $|b_j(s)|\to t$. Dominated convergence gives $\|b_j\|_2^2\to t^2$. Passing to the limit in \eqref{eq:profilelower} proves sharpness of \eqref{eq:sharp}. Nonattainment was proved in Section~\ref{sec:profile}.

\head{Case $1\le p<2$}
Take a nonzero smooth function $\psi$ compactly supported in $(0,1)$, extended by zero to $\R$. For $0<\eps<1/4$ define on $[0,1]$
\[
 b_\eps(s)=c_p\eps^{-1/p}
 \left[\psi\left(\frac{s}{\eps}\right)-
       \psi\left(\frac{s-\tfrac12}{\eps}\right)\right]
\]
and extend periodically. The two bumps are disjoint, have opposite integrals and vanish near the endpoints. A change of variable in each bump yields
\[
 \|b_\eps\|_q^q=2c_p^q\eps^{1-q/p}\|\psi\|_q^q,\qquad 1\le q<\infty.
\]
Choose $c_p=\frac{t}{2^{1+1/p}\|\psi\|_p}$. Taking $q=p$ gives $\|b_\eps\|_p=\tfrac t2$. Taking $q=2$ gives $\|b_\eps\|_2^2\to\infty$ because $1-2/p<0$. Equation~\eqref{eq:profilelower} proves unboundedness.

In both cases the limit $L\to\infty$ was taken before varying $j$ or $\eps$. No uniform estimates for the derivatives of the entire family of profiles are required.
\end{proof}

\newpage
\section[The Yamabe constant]{Total scalar curvature and the Yamabe constant}\label{sec:yam}
Theorem~\ref{thm:sharp} permits $\avg_g>0$. This is a condition on one metric. The Yamabe constant tests every metric in its conformal class. We explain why this distinction matters here.

\subsection{A test function on the hyperbolic region}
Use the normalization
\begin{equation}\label{eq:yam}
 Y(M,[g])=\inf_{0\ne v\in C^\infty(M)}
 \frac{\displaystyle\int_M\left(\frac{4(n-1)}{n-2}|\nabla v|^2+R_gv^2\right)\dv_g}
 {\displaystyle\left(\int_M|v|^{2n/(n-2)}\dv_g\right)^{(n-2)/n}} .
\end{equation}
Test this quotient before either scaling or conformal deformation, in $G_{L,B}$. Choose $v_L$ equal to one in the hyperbolic region up to $r=L-1$ on each cusp. Decrease it smoothly to zero before $r=L$, using a translate of a fixed cutoff, and extend by zero. The gradient is bounded and supported in the last unit of each cusp, of total volume $O(e^{-mL})$. Consequently
\[
 \int_M|\nabla v_L|^2\dv_G=O(e^{-mL}),\qquad
 \int_M R_Gv_L^2\dv_G\longrightarrow-AV .
\]
The denominator tends to $V^{(n-2)/n}>0$. This proves $Y(M,[G_{L,B}])<0$ for large $L$. If one uses only positive test functions, replace $v_L$ by $v_L+\eps$ and let $\eps\downarrow0$ with $L,B$ fixed.

Every subsequent change is conformal. Hence our metrics with positive mean scalar curvature still lie in negative Yamabe classes. They do not meet the hypothesis of the three-dimensional conjecture in \cite[Conjecture~1 of the preprint]{GW3}.

\subsection{A four-dimensional correction and its optimal coefficient}
For a closed four-manifold set $R_-=\max\{-R_g,0\}$ and $Y_-= \max\{-Y(M,[g]),0\}$. The Yamabe argument of Barbosa \cite{Barbosa} gives
\begin{equation}\label{eq:repair}
 \oscR(g)-12\|E_g\|_2^2\le Y_-^2\le\int_M R_-^2\dv_g .
\end{equation}
For clarity, \eqref{eq:cgb} makes $Q(g)=\int_M R_g^2\dv_g-12\|E_g\|_2^2$ conformally invariant. Evaluating it at a unit-volume Yamabe minimizer, whose scalar curvature is the constant $Y=Y(M,[g])$, gives $Q(g)\le Y^2$. It follows that
\[
 \oscR(g)-12\|E_g\|_2^2
 \le Y^2-\avg_g^2\vol_g M .
\]
For $Y\ge0$, the constant test function in \eqref{eq:yam} gives $0\le Y\le\avg_g\sqrt{\vol_g M}$, so the right side is nonpositive. For $Y<0$ we simply drop the negative term. Finally,
\[
 \int_M(6|\nabla v|^2+R_gv^2)\dv_g
 \ge -\|R_-\|_2\left(\int_M v^4\dv_g\right)^{1/2}
\]
gives $Y\ge-\|R_-\|_2$ by \eqref{eq:yam}. This proves both inequalities in \eqref{eq:repair}.

\newpage
\head{Sharpness even for positive mean}
On $S^4$ take $b=0$, $F=0$ and $a=1$ in \eqref{eq:perturb}. Then $\avg_{\widehat g_L}>0$ tends to zero, $\|E_{\widehat g_L}\|_\infty\to0$ and $\cW(\widehat g_L)\to0$. By \eqref{eq:gb}, $\oscR(\widehat g_L)\to384\pi^2$. With $g=\widehat g_L$ of unit volume we obtain
\[
 \underbrace{\oscR(g)-12\|E_g\|_2^2}_{\displaystyle\to\,384\pi^2}
 \ \le\ Y_-^2\ \le\ \int_{S^4}R_-^2\dv_g
 \ \le\ \underbrace{\oscR(g)+\avg_g^2}_{\displaystyle\to\,384\pi^2}.
\]
Both middle expressions converge to $384\pi^2$. Thus the coefficient one in front of either correction $Y_-^2$ or $\int R_-^2\dv_g$ cannot be reduced. The same calculation gives
\[
 Y(S^4,[\widehat g_L])\longrightarrow-\sqrt{384\pi^2}.
\]

\section*{Declaration on the use of AI tools}
ChatGPT (OpenAI) was used during the preparation of this manuscript for language editing and for assistance with mathematical exploration, including checking and refining parts of the arguments. The author reviewed the resulting text and mathematical arguments and takes responsibility for the content of the manuscript.

\end{document}